\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=25mm]{geometry}
\numberwithin{equation}{section}
\newtheorem{conjecture}{Conjecture}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\disc}{disc}

\title[Extremal sign matrices without zero-sum squares]{Extremal sign matrices without zero-sum squares}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}

\date{}

\begin{document}

\begin{abstract}
A zero-sum square in a sign matrix is an axis-parallel square with two entries of each sign at its vertices.
In their 2021 paper, Ar\'evalo, Montejano and Rold\'an-Pensado studied zero-sum squares as a variant of Erickson's problem.
Johnston proved that for $n\ge5$ every non-split $n\times n$ sign matrix $A=(a_{ij})$ without a zero-sum square satisfies $|\sum_{i,j}a_{ij}|>n^2/4$.
In this paper, we prove that for $n\ge9$ the minimum of $|\sum_{i,j}a_{ij}|$ over all such matrices is $n^2-2\lceil n/2\rceil^2$, confirming Johnston's conjecture.
We also prove that the extremal matrix is unique up to reflections and a change of all signs.
\end{abstract}
\maketitle

\section{Introduction}

Let $A=(a_{ij})_{0\le i,j<n}$ be a matrix with entries in $\{-1,1\}$ and let $\disc(A)=\sum_{i,j}a_{ij}$ be its discrepancy.
For integers $d\ge1$ and $0\le i,j<n-d$, let
\[
Q(i,j;d)=\{(i,j),(i+d,j),(i,j+d),(i+d,j+d)\}.
\]
We call $Q(i,j;d)$ a \emph{square} of side $d$ and say that it is \emph{zero-sum} if the sum of the four entries is zero.

In 1996, Erickson \cite[Open Problem 4]{E} asked for the smallest $n$ such that every $n\times n$ sign matrix contains a square with all four entries equal.
Bacher and Eliahou \cite{BE} proved that this number is $15$.
Ar\'evalo, Montejano and Rold\'an-Pensado \cite{AMR} studied the corresponding problem for squares with two entries of each sign.
A constant matrix has no zero-sum square, so they imposed a bound on $|\disc(A)|$.

Even when $|\disc(A)|=n$, a zero-sum square need not exist.
We call $A$ \emph{split} if, up to reflections in the horizontal and vertical axes, there is an integer $0\le t\le 2n-1$ such that
\[
a_{ij}=-1\quad\text{if and only if}\quad i+j<t.
\]
A half-turn followed by a change of all signs replaces $t$ by $2n-1-t$.
Thus $A$ is split if and only if $-A$ is split.
When the negative positions are those with $i+j<t$, the entries of $Q(i,j;d)$ with index sum $i+j+d$ have the same sign, and at least one of the other two has this sign.
Hence a split matrix has no zero-sum square.
For $t=n$ the number of negative entries is $n(n+1)/2$ and $\disc(A)=-n$.

For $n\ge5$, Ar\'evalo, Montejano and Rold\'an-Pensado \cite[Theorem 3]{AMR} proved that every non-split $n\times n$ sign matrix with $|\disc(A)|\le n$ contains a zero-sum square.
They conjectured that for each $c>0$ the same conclusion holds for $|\disc(A)|\le cn$ and all sufficiently large $n$ \cite[Conjecture 5]{AMR}.
Johnston \cite[Theorem 2]{J} proved that $|\disc(A)|\le n^2/4$ suffices for every $n\ge5$.

The construction in \cite[Section 1]{AMR} has negative entries precisely at pairs of odd indices in our notation.
Johnston \cite[Section 3]{J} considered the same construction with both indices even.
If $n$ is even, a half-turn transforms one matrix into the other.
For odd $n\ge5$ the number of negative entries increases from $\lfloor n/2\rfloor^2$ to $\lceil n/2\rceil^2$, so the absolute discrepancy decreases by $2n$.
For $9\le n\le32$, Johnston \cite[Section 3]{J} verified by computer that the matrix with negative entries at pairs of even indices minimizes $|\disc(A)|$ among all non-split $n\times n$ sign matrices without a zero-sum square.
He also verified uniqueness up to reflections and a change of all signs.
For general $n$ he proposed the following conjecture \cite[Conjecture 9]{J}.

\begin{conjecture}\label{conj:johnston}
Let $n\ge9$ and let $A$ be a non-split $n\times n$ sign matrix.
If
\[
|\disc(A)|\le
\begin{cases}
n^2/2-1 & \text{if $n$ is even},\\
(n-1)^2/2-2 & \text{if $n$ is odd},
\end{cases}
\]
then $A$ contains a zero-sum square.
\end{conjecture}

We prove Conjecture~\ref{conj:johnston} and determine all matrices attaining the minimum.

\begin{theorem}\label{thm:minimum}
Let $n\ge9$.
Among all non-split $n\times n$ sign matrices $A$ without a zero-sum square, the minimum of $|\disc(A)|$ is
\[
n^2-2\lceil n/2\rceil^2=
\begin{cases}
n^2/2 & \text{if $n$ is even},\\
(n-1)^2/2-1 & \text{if $n$ is odd}.
\end{cases}
\]
\end{theorem}

\begin{theorem}\label{thm:equality}
Let $n\ge9$ and let $A$ be a non-split $n\times n$ sign matrix without a zero-sum square.
Then $|\disc(A)|=n^2-2\lceil n/2\rceil^2$ if and only if, up to reflections in the horizontal and vertical axes and a change of all signs, $a_{ij}=-1$ precisely when both $i$ and $j$ are even.
\end{theorem}

Let $\nu(U)$ denote the number of negative entries of a sign matrix $U$.
Since $\disc(A)=n^2-2\nu(A)$, the lower bound in Theorem~\ref{thm:minimum} follows if $\nu(A)\le\lceil n/2\rceil^2$ after a possible change of all signs.
We call a consecutive $2\times2$ submatrix a \emph{block}.
If $A$ has no zero-sum square, each block has a majority sign.
When every block has positive majority, pairing consecutive rows and columns yields $\nu(A)\le\lceil n/2\rceil^2$.
In Section~\ref{sec:structure} we show that a change of majority sign forces a triangle of equal entries at a corner.
In Section~\ref{sec:count} we prove that if $A$ is non-split and the majority sign changes, then $\nu(A)<\lceil n/2\rceil^2$ after a possible change of all signs.
In Section~\ref{sec:equality} we determine the positions of the negative entries when equality holds.
Section~\ref{sec:checkerboard} relates zero-sum squares with equal signs at opposite vertices to common-centroid layouts, which reduce device mismatch due to linear process gradients in analog circuits \cite[Section~I]{KMSHLS}.
We prove in Theorem~\ref{thm:checkerboard} that if every row and every column of $A$ has sum zero, then among its $2\times2$ principal submatrices there are exactly $n/2$ more such squares than squares with all four entries equal.

\section{Changes in the majority sign}\label{sec:structure}

In the proofs of Theorems~\ref{thm:minimum} and~\ref{thm:equality} we assume that $n\ge9$ and that $A$ has no zero-sum square.
No square has exactly two negative entries.
Thus if two entries of a square have opposite signs, the other two are equal.
Also, if two entries are negative, at least one of the other two is negative.

Let $B=(b_{ij})_{0\le i,j\le n-2}$, where $b_{ij}$ is the majority sign of the block $Q(i,j;1)$.
Two positions in $B$ are adjacent if they differ by one in exactly one index and agree in the other.
An edge joins two adjacent positions.
A negative entry of $A$ is \emph{isolated} if every block containing it has no other negative entry.

In either matrix the distance of a position from a corner is the sum of its horizontal and vertical distances from that corner.
The positions at distance less than $t$ form a \emph{triangle of size $t$} at the corner.
An edge is on the boundary of a triangle if exactly one endpoint belongs to the triangle.

Ar\'evalo, Montejano and Rold\'an-Pensado \cite[Lemma 8]{AMR} studied extensions of split submatrices by one row or column.
In the next lemma an edge joining opposite signs in $B$ determines a $2\times3$ or $3\times2$ submatrix of $A$ from which the signs at a corner can be recovered.

\begin{lemma}\label{lem:local}
Every edge joining opposite signs in $B$ is on the boundary of a triangle of size $t-1$ at a corner of $B$, where $2\le t\le n-1$.
In the corresponding $(t+1)\times(t+1)$ corner of $A$, the entries at distance less than $t$ from the corner have one sign and all the others have the opposite sign.
Every edge on the boundary of this triangle in $B$ joins opposite signs.
\end{lemma}

\begin{proof}
We first determine the two blocks corresponding to the endpoints of the edge.
Transposition preserves the squares and the class of split matrices, so we may assume that the blocks share a column.
The two entries in the common column have opposite signs, since two equal entries would determine the majority sign of both blocks.
Thus each of the other two columns is constant, and the signs in these columns are opposite.
We may change all signs so that the left column is negative and reflect in the horizontal axis so that the upper entry of the common column is negative.
The entries in rows $r,r+1$ and columns $c-1,c,c+1$ are then
\begin{equation}\label{eq:pattern}
\begin{pmatrix}
-1&-1&1\\
-1&1&1
\end{pmatrix}.
\end{equation}
Let $t=r+c+1$.
A half-turn followed by a change of all signs preserves \eqref{eq:pattern} and replaces $(r,c)$ by $(n-2-r,n-1-c)$, so that $t$ becomes $2n-1-t$.
Since $2\le r+c+1\le2n-3$, we may assume that $2\le t\le n-1$.

We show that \eqref{eq:pattern} also holds at $(r-1,c+1)$ if $r>0$.
In row $r-1$ the entries in columns $c-1,c+1$ are equal by $Q(r-1,c-1;2)$, and those in columns $c,c+1$ are equal by $Q(r-1,c;1)$.
The three entries are negative, since otherwise $Q(r-1,c-1;1)$ would be zero-sum.
Since $r+c\le n-2$ and $r>0$, we have $c+2\le n-1$.
In column $c+2$ the entries in rows $r-1,r+1$ are equal by $Q(r-1,c;2)$, and those in rows $r-1,r$ are equal by $Q(r-1,c+1;1)$.
Since $a_{r,c+1}=a_{r+1,c+1}=1$, the square $Q(r,c+1;1)$ forces all three entries in column $c+2$ to be positive.
This proves \eqref{eq:pattern} at $(r-1,c+1)$.

For the step from $(r,c)$ to $(r+1,c-1)$, we need row $r+2$ and column $c-2$.
Both exist if $c>1$, since $r+c\le n-2$.
In the $3\times4$ submatrix in rows $r,\ldots,r+2$ and columns $c-2,\ldots,c+1$, a half-turn and a change of all signs place \eqref{eq:pattern} in the lower left corner.
All six squares used to extend the pattern from the lower left to the upper right lie in this $3\times4$ submatrix.
The argument for the upper right corner then yields \eqref{eq:pattern} at $(r+1,c-1)$ in the original matrix.
Thus \eqref{eq:pattern} holds whenever $r+c=t-1$ and $0\le r\le t-2$.
For $r=t-2$ and $c=1$, row $t$ still exists.
In this row the entries in columns $0,2$ are equal by $Q(t-2,0;2)$ and those in columns $0,1$ are equal by $Q(t-1,0;1)$.
Since $a_{t-1,1}=a_{t-1,2}=1$, we have $a_{t,0}=a_{t,1}=a_{t,2}=1$.

We now determine all entries with $0\le i,j\le t$.
By \eqref{eq:pattern} and the first three entries of row $t$, the entries with $i+j=t-1$ are negative and those with $i+j\in\{t,t+1\}$ are positive.
For $s=i+j\le t-2$ we proceed by decreasing induction on $s$.
Let $d=\lceil(t-s)/2\rceil$.
Then $i+d,j+d\le s+d<t$ and $s+2d\in\{t,t+1\}$.
In $Q(i,j;d)$ the two entries with index sum $s+d$ are negative by induction, and $a_{i+d,j+d}=1$.
Hence $a_{ij}=-1$.
For $i+j>t$, let $d=i+j-t$.
Then $1\le d\le\min\{i,j\}$, and in $Q(i-d,j-d;d)$ the two entries with index sum $t$ are positive.
Since $2t-i-j<t$, we have $a_{i-d,j-d}=-1$ and hence $a_{ij}=1$.

For $0\le i,j<t$ the block $Q(i,j;1)$ has negative majority exactly when $i+j\le t-2$.
Both endpoints of every boundary edge of this triangle belong to these $t$ rows and columns of $B$.
In particular, $(r,c-1)$ and $(r,c)$ have index sums $t-2$ and $t-1$.
Thus the original edge lies on the boundary, and every boundary edge joins opposite signs.
\end{proof}

We call $t$ the parameter of the corner in Lemma~\ref{lem:local}.

\begin{lemma}\label{lem:triangles}
After a possible change of all signs in $A$, the negative positions of $B$ form a union of disjoint triangles at the corners, at most one at each corner.
Each triangle of size $t-1$ in this union corresponds to a negative triangle of size $t$ in $A$ as in Lemma~\ref{lem:local}.
If two adjacent corners have parameters $t,u$, then $t+u\le n-1$.
All negative entries of $A$ not in its corner triangles are isolated.
\end{lemma}

\begin{proof}
We first compare the parameters of the triangles obtained from all edges joining opposite signs in $B$.
At any one corner the first change of sign along either side of $A$ determines $t$ uniquely by Lemma~\ref{lem:local}.
For adjacent corners with parameters $t,u$, we claim that $t+u\le n-1$.
By symmetry we may assume that the corners are the upper left and the upper right.
If $t+u>n$, the intervals $[0,t-1]$ and $[n-u,n-1]$ in row zero overlap.
All entries in their union have the same sign, contrary to $a_{0,t-1}\ne a_{0,t}$.
If $t+u=n$, the two triangles in $A$ have opposite signs since $n-u=t$.
The position $(1,t-1)$ belongs to both corner submatrices of Lemma~\ref{lem:local} and has distances $t$ and $u+1$ from the two corners.
Its sign would have to be opposite to both signs, a contradiction.

We next show that all the triangles in $B$ have the same sign.
For adjacent corners the sum of the maximum distances of their triangles from the corners is $(t-2)+(u-2)\le n-5$, whereas the distance between the corners of $B$ is $n-2$.
For opposite corners this sum is at most $2n-6$, whereas the distance is $2n-4$.
Thus the triangles are disjoint and no edge joins two of them.
By Lemma~\ref{lem:local}, the edges joining opposite signs are exactly the boundary edges of these triangles.
If we reverse the signs in the triangles of $B$ alone, each such edge has just one endpoint whose sign changes.
All adjacent entries then agree, so the resulting matrix is constant.
Replacing $A$ by $-A$ if necessary, we may assume that this constant is positive.
For this choice of $A$, the majority signs in $B$ are negative precisely in the triangles, and Lemma~\ref{lem:local} determines the corresponding negative triangles in $A$.

Finally, a block with two or more negative entries has negative majority.
Its index belongs to a triangle in $B$, so the block lies in the corresponding corner submatrix of Lemma~\ref{lem:local}.
Every negative entry in this block belongs to the negative triangle in $A$.
Hence all other negative entries of $A$ are isolated.
\end{proof}

\begin{proposition}\label{prop:corners}
If $B$ is nonconstant, then either there is exactly one triangle in Lemma~\ref{lem:triangles}, or there are two triangles at opposite corners and both parameters are $2$.
\end{proposition}

\begin{proof}
After a possible change of all signs, we may assume that the negative positions of $B$ are precisely those in the triangles of Lemma~\ref{lem:triangles}.
We first exclude a triangle at a corner adjacent to one of maximum parameter $t$.
Assume to the contrary that two such corners exist.
By symmetry we may suppose that the upper left corner has maximum parameter $t$ and that the upper right corner has parameter $u$.
Let $x=t-1$, $y=n-u$ and $d=y-x$.
By Lemma~\ref{lem:triangles}, $t+u\le n-1$, so $d\ge2$.
Since $t,u\ge2$, we have $x-1\ge0$, $y+1\le n-1$ and $d+1\le n-1$.
The entries in row zero and columns $x-1,x,y,y+1$ are negative.
Each of the squares $Q(0,x;d)$, $Q(0,x-1;d+1)$ and $Q(0,x;d+1)$ must therefore have a negative entry in its bottom row.
The three pairs of bottom positions are
\[
\{(d,x),(d,y)\},\qquad
\{(d+1,x-1),(d+1,y)\},\qquad
\{(d+1,x),(d+1,y+1)\}.
\]
These six positions are distinct and lie in the two blocks $Q(d,x-1;1)$ and $Q(d,y;1)$.

Both blocks have positive majority.
Indeed, row $d$ of $B$ has distance $n-2-d=t+u-3\ge t-1$ from the bottom row, whereas every position in a lower triangle has distance at most $t-2$ from that row.
The distances of both indices from the upper left corner are at least $d+x-1=y-1\ge t$.
Their distances from the upper right corner are at least $d+n-2-y=d+u-2\ge u$.
Thus the two blocks contain at most two negative entries in total, whereas the three disjoint pairs require at least three, a contradiction.

Only the opposite corner can now have a second triangle.
Suppose that it has parameter $u$ and that $t\ge3$.
All four entries of the upper left block are negative and at least three entries of the lower right block are negative.
Thus at least three of the four squares $Q(i,j;n-2)$ with $i,j\in\{0,1\}$ have negative entries at $(i,j)$ and $(i+n-2,j+n-2)$.
Each of these squares has a further negative entry in one of the other two corner blocks.
The positions $(i,j+n-2)$ and $(i+n-2,j)$ are distinct as $(i,j)$ varies.
The other two corner blocks therefore contain at least three negative entries in total, contrary to their positive majorities.
Consequently, if there are two triangles, then $t=u=2$.
\end{proof}

\section{Counting the negative entries}\label{sec:count}

For the next three lemmas suppose that $B$ is nonconstant and that the signs are as in Lemma~\ref{lem:triangles}.
By symmetry we may assume that the upper left corner has maximum parameter $t$.
For $1\le s\le n$, let $P_s$ be the submatrix of $A$ in rows and columns $0,\ldots,s-1$.
We say that $P_s$ has the prescribed signs if, for $0\le i,j<s$, we have $a_{ij}=-1$ exactly when $i+j<t$.
By Lemma~\ref{lem:local}, $P_{t+1}$ has the prescribed signs.
By Lemma~\ref{lem:triangles} and Proposition~\ref{prop:corners}, every negative entry beyond the upper left triangle is isolated unless $t=2$ and a second triangle occurs at the lower right corner.

Let $T=\lfloor3t/2\rfloor$.
Ar\'evalo, Montejano and Rold\'an-Pensado \cite[Lemma 9]{AMR} compared entries in a row or column beyond a split submatrix.
Their extension to $P_{\min\{n,T\}}$ and the restrictions on subsequent rows and columns appear in \cite[Claims 13 and 14]{AMR} and \cite[Lemma 3]{J}.
We derive the restrictions directly for a corner $P_s$ and show that when $t$ is odd and $n\ge T+2$ the prescribed signs extend to $P_{T+1}$.

\begin{lemma}\label{lem:extension}
Let $t\ge3$.
Then $P_{\min\{n,T\}}$ has the prescribed signs.
If $t$ is odd and $n\ge T+2$, then $P_{T+1}$ also has the prescribed signs.

Moreover, suppose that $P_s$ has the prescribed signs for some $t+1\le s<n$.
For $1\le r\le t-2$ let $q=s+r-1$.
If $q<n$, then $a_{qq}=1$, and for $0\le i<s$ we have
\begin{equation}\label{eq:interval}
a_{iq}=-1\ \text{or}\ a_{qi}=-1
\quad\Longrightarrow\quad
\left\lceil\frac{t-r}{2}\right\rceil\le i\le q-t.
\end{equation}
\end{lemma}

\begin{proof}
We first prove \eqref{eq:interval} and $a_{qq}=1$ under the assumptions on $s,r,q$.
Let $0\le i<k<s$ with $k>2i+q-t$.
In $Q(i,q-k+i;k-i)$ the left column belongs to $P_s$, since $0\le q-k+i<t-i$.
The two index sums in that column are $q-k+2i<t$ and $q+i\ge t$.
The entries in the left column have opposite signs, so $a_{iq}=a_{kq}$.

For $i=0$ we obtain $a_{0q}=a_{kq}$ for $q-t+1\le k\le s-1$.
These are $t-r\ge2$ consecutive values of $k$.
By Proposition~\ref{prop:corners}, $t\ge3$ excludes a second triangle.
Since $q\ge s>t$, every negative entry in column $q$ is isolated.
The $t-r$ equal consecutive entries cannot all be negative, so $a_{0q}=a_{kq}=1$ throughout this range.
For $k=s-1$ the comparison yields $a_{iq}=a_{s-1,q}=1$ whenever $2i<t-r$.
This proves \eqref{eq:interval} for column $q$, and transposition proves it for row $q$.
Since $a_{00}=-1$ and $a_{0q}=a_{q0}=1$, the square $Q(0,0;q)$ forces $a_{qq}=1$.

We next extend the prescribed signs from $P_s$ to $P_{s+1}$ for $t+1\le s<\min\{n,T\}$.
For $r=1$ we have $q=s$, and the interval in \eqref{eq:interval} is empty since $s-t<\lfloor t/2\rfloor$.
Thus all entries in the new row and column of $P_{s+1}$ are positive.
Starting with $P_{t+1}$, we obtain the prescribed signs in $P_{\min\{n,T\}}$ by induction.

Finally, let $t=2h+1$ and $n\ge T+2$.
The only possible negative entries in the new row and column of $P_{T+1}$ are $a_{hT}$ and $a_{Th}$, since for $s=T$ and $r=1$ the interval in \eqref{eq:interval} consists only of $h=T-t$.
Since $a_{hh}=-1$ and $a_{TT}=1$, the square $Q(h,h;t)$ implies $a_{hT}=a_{Th}$.
If both entries are negative, isolation implies $a_{h-1,T+1}=a_{T+1,h-1}=1$.
In $Q(h-1,h;t+1)$ the entries at $(h-1,h)$ and $(T,h)$ are negative.
Since $(h-1)+(t+1)=T$ and $h+(t+1)=T+1$, the fourth entry $a_{T,T+1}$ must be negative.
The transposed square forces $a_{T+1,T}=-1$.
These two negative entries belong to the same block, contrary to isolation.
Thus $P_{T+1}$ has the prescribed signs.
\end{proof}

When there is only one triangle, a strict bound on a corner suffices.
Indeed, let $m$ be an even integer with $t\le m\le n$.
We pair the rows and columns of $A$ consecutively starting at zero, with a final singleton in each direction if $n$ is odd.
The submatrix $P_m$ consists of $(m/2)^2$ of the resulting rectangles.
Every negative entry in the other rectangles is isolated, so each of these rectangles contains at most one negative entry.
Consequently,
\begin{equation}\label{eq:partition}
\nu(A)\le\nu(P_m)+\lceil n/2\rceil^2-(m/2)^2.
\end{equation}
Thus it suffices to prove $\nu(P_m)<\lceil m/2\rceil^2$ for some even $m$ with $t\le m\le n$ or for $m=n$.

\begin{lemma}\label{lem:large}
If $A$ is non-split and $t\ge4$, then $\nu(A)<\lceil n/2\rceil^2$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:extension}, $n>T$, since otherwise $A=P_n$ would be split.
The first $t$ rows of $P_T$ contain $t,t-1,\ldots,1$ negative entries and all other rows are positive, so $\nu(P_T)=t(t+1)/2$.
By Proposition~\ref{prop:corners} there is only one triangle.

Suppose first that $T$ is even and let $m=\min\{T+2,n\}$.
For $s=T$ and $r\in\{1,2\}$ with $q=T+r-1<m$, the interval in \eqref{eq:interval} is contained in $[\lfloor t/2\rfloor-1,\lfloor t/2\rfloor+1]$.
Thus in the first $T$ rows all negative entries in columns $T,\ldots,m-1$ are confined to these three consecutive rows.
Since $m-T\le2$, the first two rows of this interval together contain at most one such entry by isolation, and the third row contains at most one.
The transposed rectangle also contains at most two negative entries, and the remaining corner of order $m-T\le2$ contains at most one.
Since $m\in\{T+1,T+2\}$, we obtain
\[
\nu(P_m)\le\frac{t(t+1)}2+5<\frac{(T+2)^2}{4}=\lceil m/2\rceil^2.
\]
For $t=4$ the strict inequality is $15<16$.
For $t\ge6$ it follows from $T\ge(3t-1)/2$ and
\[
\frac{(T+2)^2}{4}-\frac{t(t+1)}2-5\ge\frac{t^2+10t-71}{16}>0.
\]

Suppose next that $T$ is odd and $t\ge6$.
Let $m=T+1$.
For $s=T$ and $r=1$, the only possible index in \eqref{eq:interval} is $\lfloor t/2\rfloor$, and $a_{TT}=1$.
Thus $\nu(P_m)\le t(t+1)/2+2$.
For $t=6$ we have $21+2<25=(m/2)^2$.
For $t\ge7$ the inequality $T\ge(3t-1)/2$ yields
\[
\frac{(T+1)^2}{4}-\frac{t(t+1)}2\ge\frac{(t-1)^2}{16}>2.
\]

Finally, if $t=5$, then $T=7$ and $n\ge9=T+2$.
For $m=8$, Lemma~\ref{lem:extension} yields $\nu(P_m)=15<16$.
In each case the desired bound follows from \eqref{eq:partition} if $m<n$, and directly if $m=n$.
\end{proof}

\begin{lemma}\label{lem:small}
If $t\in\{2,3\}$, then $\nu(A)<\lceil n/2\rceil^2$.
\end{lemma}

\begin{proof}
For $t=3$ we have $T=4$.
Since $n\ge9$, Lemma~\ref{lem:extension} shows that $P_5$ has the prescribed signs, so $\nu(P_5)=6$.
For $s=5$ and $r=1$ we have $a_{55}=1$, and \eqref{eq:interval} allows negative entries in column $5$ only in rows $1,2$ of $P_6$.
At most one of them is negative by isolation, and the same holds in row $5$.
Thus $\nu(P_6)\le6+2<9$, and \eqref{eq:partition} proves the assertion.

For $t=2$ we first show that $\nu(P_4)\le4$.
By Proposition~\ref{prop:corners} a second triangle can occur only at the lower right corner and then has parameter $2$.
Since $n-2>5$, the lower right triangle, if present, is disjoint from $P_6$.
Thus every negative entry of $P_6$ other than $a_{00},a_{01},a_{10}$ is isolated.
By Lemma~\ref{lem:local}, $P_3$ has the prescribed signs.
The square $Q(0,1;2)$ and its transpose imply $a_{03}=a_{23}$ and $a_{30}=a_{32}$.
Consequently the entries of $Q(0,0;3)$ and $Q(2,2;1)$ agree in three corresponding positions, and the upper left entries are $a_{00}=-1$ and $a_{22}=1$.
If these three signs were not all equal, one of the two squares would be zero-sum.
They cannot all be negative by isolation, so
\[
a_{03}=a_{23}=a_{30}=a_{32}=a_{33}=1.
\]
Since $a_{11}=a_{33}=1$, the square $Q(1,1;2)$ excludes $a_{13}=a_{31}=-1$.
This proves $\nu(P_4)\le4$.

We next prove that $\nu(P_6)\le8$.
Pairing consecutive rows and columns partitions $P_6$ into nine blocks.
The five blocks disjoint from $P_4$ contain at most one negative entry each.
If $\nu(P_4)\le3$, then $\nu(P_6)\le3+5=8$.
Thus we may assume that $\nu(P_4)=4$ and, by transposition, that $a_{13}=-1$.
It suffices to find one of the five blocks with all entries positive.
By isolation, $a_{04}=a_{14}=1$, and $Q(0,0;4)$ implies $a_{40}=a_{44}$.

If $a_{40}=a_{44}=-1$, then $a_{50}=a_{55}=a_{35}=1$ by isolation.
By $Q(0,0;5)$ we have $a_{05}=1$.
Since $a_{13}=-1$ and $a_{33}=a_{35}=1$, the square $Q(1,3;2)$ forces $a_{15}=1$.
Thus all entries of $Q(0,4;1)$ are positive.

If $a_{40}=a_{44}=1$, then $Q(1,0;3)$ forces $a_{43}=-1$.
Hence $a_{54}=1$ by isolation, $a_{41}=1$ by $Q(2,1;2)$ and $a_{50}=1$ by $Q(1,0;4)$.
The squares $Q(0,0;5)$ and $Q(0,1;4)$ now imply $a_{55}=a_{05}=a_{45}$.
Since $(5,5)$ and $(4,5)$ belong to the same block, isolation implies $a_{55}=a_{45}=1$.
Thus all entries of $Q(4,4;1)$ are positive, which completes the proof of $\nu(P_6)\le8$.

The lower right $4\times4$ corner contains at most four negative entries.
Indeed, if there is a second triangle, a half-turn reduces the assertion to the bound for $P_4$.
Otherwise all negative entries in this corner are isolated.
For $n\ge10$, the first six and the last four indices are disjoint.
In each direction we pair consecutive indices within each of the two intervals and then pair consecutive indices between them, with at most one singleton.
The upper left $6\times6$ corner contains at most eight negative entries in nine blocks, and the lower right $4\times4$ corner contains at most four in four blocks.
Every other rectangle contains at most one negative entry by isolation, whence $\nu(A)\le\lceil n/2\rceil^2-1$.

For $n=9$, the first six and the last four indices have the index $5$ in common.
We therefore partition both sets of indices into $\{0,1\},\{2,3\},\{4\},\{5,6\},\{7,8\}$.
The upper left and lower right $4\times4$ corners contain at most four negative entries each, and each rectangle not in these two corners contains at most one.
If $\nu(P_4)\le3$, then $\nu(A)\le3+4+17=24$.
If $\nu(P_4)=4$, we may assume that $a_{13}=-1$ by transposition.
Then $a_{04}=a_{14}=1$, so the rectangle $\{0,1\}\times\{4\}$ contains no negative entry.
Thus $\nu(A)<25$ in either case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimum}]
Suppose first that $B$ is nonconstant.
After a possible change of all signs as in Lemma~\ref{lem:triangles}, we may place a corner of maximum parameter at the upper left by reflections.
Lemmas~\ref{lem:large} and~\ref{lem:small} yield $\nu(A)<\lceil n/2\rceil^2$.
If $B$ is constant, we may assume that every block has positive majority.
In this case we pair consecutive rows and columns starting at zero, with a final singleton in each direction when $n$ is odd.
Each of the $\lceil n/2\rceil^2$ rectangles is contained in a block, so $\nu(A)\le\lceil n/2\rceil^2$.
In both cases $\nu(A)\le\lceil n/2\rceil^2<n^2/2$ for this choice of signs.
Since a change of all signs preserves absolute discrepancy, we have
\[
|\disc(A)|=n^2-2\nu(A)\ge n^2-2\lceil n/2\rceil^2,
\]
with strict inequality if $B$ is nonconstant.

For the reverse inequality, let $a_{ij}=-1$ precisely when $i$ and $j$ are both even.
For odd $d$ exactly one of $i,i+d$ and exactly one of $j,j+d$ are even, so $Q(i,j;d)$ has exactly one negative entry.
For even $d$ the two row indices have the same parity, as do the two column indices, so all four entries are equal.
Thus $A$ has no zero-sum square.
In a split matrix the sign changes at most once along any row, whereas in row zero of $A$ the signs alternate.
Hence $A$ is non-split, and $\nu(A)=\lceil n/2\rceil^2$ proves the assertion.
\end{proof}

\section{The equality case}\label{sec:equality}

By the proof of Theorem~\ref{thm:minimum}, equality is possible only when $B$ is constant.
In this case we may assume that every block has positive majority after a possible change of all signs.
In particular, all negative entries are isolated.
In a consecutive submatrix of even order, pairing successive rows and columns starting at its upper left corner partitions it into blocks, which we call the \emph{paired blocks}.
In the next two lemmas the row and column indices start at zero in the submatrix under consideration.

\begin{lemma}\label{lem:four}
Let $(a_{ij})_{0\le i,j<4}$ be a consecutive $4\times4$ submatrix containing no zero-sum square.
Suppose that every block has positive majority and each paired block has a negative entry.
If $a_{22}=-1$, then the negative positions are $(0,0),(0,2),(2,0),(2,2)$.
\end{lemma}

\begin{proof}
We first show that $a_{00}=-1$.
By isolation at $(2,2)$, the negative entry in the upper right block lies in row zero and the one in the lower left block lies in column zero.
Also $a_{11}=a_{21}=a_{23}=a_{33}=1$.
If $a_{01}=-1$, then $a_{02}=1$ by isolation and hence $a_{03}=-1$.
Since $a_{21}=a_{23}=1$, the square $Q(0,1;2)$ would be zero-sum.
Transposition excludes $a_{10}=-1$, so $a_{00}=-1$.

It remains to determine the negative positions in the upper right and lower left blocks.
Since $a_{33}=1$, the square $Q(0,0;3)$ implies $a_{03}=a_{30}$.
If both are negative, then $a_{02}=a_{20}=1$ and $Q(0,0;2)$ is zero-sum.
Hence $a_{03}=a_{30}=1$ and $a_{02}=a_{20}=-1$.
\end{proof}

\begin{lemma}\label{lem:six}
Let $(a_{ij})_{0\le i,j<6}$ be a consecutive $6\times6$ submatrix containing no zero-sum square.
Suppose that every block has positive majority and each paired block has a negative entry.
Then the nine negative entries have the same relative position in their paired blocks.
\end{lemma}

\begin{proof}
We first determine the negative entries in the top row and left column of paired blocks.
Reflections of the $6\times6$ submatrix permute the paired blocks and interchange the two rows or the two columns within each block.
Thus we may assume that the negative entry in the central block is at $(2,2)$.
Lemma~\ref{lem:four} applied to the upper left $4\times4$ submatrix yields $a_{00}=a_{02}=a_{20}=-1$.
Since $a_{02}=a_{22}=-1$, at least one of $a_{04},a_{24}$ is negative by $Q(0,2;2)$.
If $a_{24}=-1$, Lemma~\ref{lem:four} applied to rows $0,\ldots,3$ and columns $2,\ldots,5$ implies $a_{04}=-1$ as well.
Thus $a_{04}=-1$, and by transposition $a_{40}=-1$.

We next show that $a_{44}=-1$.
Since $a_{00}=-1$ and $a_{05}=a_{50}=1$, we have $a_{55}=1$ by $Q(0,0;5)$.
If $a_{44}=1$, one of $a_{45},a_{54}$ is negative, and by transposition we may assume that $a_{45}=-1$.
Every entry of row $1$ is positive since the three paired blocks in rows $0,1$ have their negative entries in row zero.
By $Q(1,2;3)$ we have $a_{42}=1$ since $a_{45}=-1$, and by $Q(1,0;3)$ we have $a_{43}=1$ since $a_{40}=-1$.
Also $a_{53}=1$ by $Q(2,0;3)$ since $a_{20}=-1$ and $a_{23}=a_{50}=1$.
The paired block in rows $4,5$ and columns $2,3$ must contain a negative entry, so $a_{52}=-1$.
Since $a_{22}=a_{52}=-1$ and $a_{55}=1$, the square $Q(2,2;3)$ forces $a_{25}=-1$.
Then $Q(2,3;2)$ is zero-sum since $a_{23}=a_{43}=1$ and $a_{25}=a_{45}=-1$, a contradiction.

Thus $a_{44}=-1$.
By Lemma~\ref{lem:four} applied to rows and columns $2,\ldots,5$, we have $a_{24}=a_{42}=-1$.
Hence all nine negative entries are in the upper left positions of their paired blocks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equality}]
Suppose that $|\disc(A)|=n^2-2\lceil n/2\rceil^2$.
By the proof of Theorem~\ref{thm:minimum}, $B$ is constant, and after a possible change of all signs we have $b_{ij}=1$ for all $i,j$ and $\nu(A)=\lceil n/2\rceil^2$.
In any partition into consecutive pairs of rows and columns, with one singleton in each direction for odd $n$, each rectangle contains at most one negative entry.
Since there are $\lceil n/2\rceil^2$ rectangles, each contains exactly one.

Suppose that $n$ is odd and let $i,j$ be even indices.
There are $i$ indices before row $i$ and $n-1-i$ after it, both even numbers.
Thus we may pair consecutive rows with row $i$ as the singleton.
Likewise we may make column $j$ the singleton.
The rectangle $\{i\}\times\{j\}$ must contain a negative entry, so $a_{ij}=-1$.
These $\lceil n/2\rceil^2$ positions account for all negative entries.

Suppose that $n$ is even.
Since $n/2\ge3$, any two consecutive paired blocks in the same row or column of the array of paired blocks lie in a $3\times3$ subarray of consecutive paired blocks.
By Lemma~\ref{lem:six}, the negative entries in these two blocks have the same relative position.
Thus the relative position is constant along every row and every column of the array of paired blocks, and hence throughout $A$.
Since $n$ is even, a horizontal reflection interchanges the two row positions in every paired block, and a vertical reflection interchanges the two column positions.
Thus we may assume that all negative entries are in the upper left positions, precisely at pairs of even indices.

Conversely, the matrix in the proof of Theorem~\ref{thm:minimum} attains the minimum, and both reflections and a change of all signs preserve $|\disc(A)|$ and the absence of zero-sum squares.
\end{proof}

The restriction $n\ge9$ in Theorem~\ref{thm:minimum} is necessary.
The matrix of order $8$ in \cite[Figure 7]{J} has negative positions
\[
\{(i,j):i+j<5\}\cup\{(2,7),(7,2)\}.
\]
Its discrepancy is $64-2\cdot17=30<32$ and the signs in row $2$ change twice, so the matrix is non-split.
Any square avoiding the two additional positions has the same signs as in a split matrix.
By transposition it suffices to consider a square containing $(2,7)$.
If the square has a vertex in row $7$, its side is $5$ and its other vertices are $(2,2),(7,2),(7,7)$, so it has three negative entries.
Otherwise the two rows are $i,i+d$ with $2\in\{i,i+d\}$ and $i+d\le6$, and the columns are $7-d,7$.
If $i=2$, then $d\le4$, and if $i+d=2$, then $d\le2$.
In both cases $i+7-d\ge5$, so only $(2,7)$ is negative.
Thus the matrix has no zero-sum square.

\section{Checkerboard zero-sum squares}\label{sec:checkerboard}

A $2\times2$ sign matrix is a \emph{checkerboard} if the two diagonal entries have one sign and the two off-diagonal entries have the opposite sign.
Thus $Q(i,j;d)$ is a \emph{checkerboard square} if $a_{ij}=a_{i+d,j+d}=-a_{i+d,j}=-a_{i,j+d}$.
We call a square \emph{monochromatic} if its four entries are equal.

Suppose that four unit cells of equal weight occupy the vertices of a zero-sum square.
The two positive entries correspond to the cells of one device and the two negative entries to those of the other.
The centroids coincide \cite[Section~I]{KMSHLS} precisely when the two pairs have the same midpoint, that is, when each pair occupies opposite vertices \cite[Figure~1(b)]{HDXC}.
Let $\varepsilon_r$ be the sign at $(x_r,y_r)$ for $1\le r\le4$ and let $f(x,y)=\alpha x+\beta y+\gamma$ describe the variation due to a linear process gradient.
By considering the functions $1,x,y$, we see that $\sum_{r=1}^4\varepsilon_r f(x_r,y_r)=0$ for every affine function $f$ if and only if
\[
\sum_{r=1}^4\varepsilon_r=0,\qquad \sum_{r=1}^4\varepsilon_r x_r=0,\qquad \sum_{r=1}^4\varepsilon_r y_r=0.
\]
The first equality requires two entries of each sign and the other two require the centroids to coincide.

A $2\times2$ sign matrix is a checkerboard precisely when every row and every column has sum zero.
Since each of these sums belongs to $\{-2,0,2\}$, this is also the zero-sum condition modulo $p$ of Balister, Caro, Rousseau and Yuster \cite{BCRY} for every integer $p\ge3$.
After replacing $-1$ by $0$, we obtain a checkerboard in the sense of Ellison, Jouve and Stone \cite[Section~1]{EJS}.
Ryser's interchange \cite[Section~3]{Ryser} switches the zeros and ones of a checkerboard without changing the row or column sums.
The row and column distances may differ in such an interchange but are equal in a principal submatrix of order two.

If every row and every column of $A$ has sum zero, then
\[
\sum_{i,j}a_{ij}f(i,j)=\sum_i(\alpha i+\gamma)\sum_j a_{ij}+\beta\sum_j j\sum_i a_{ij}=0.
\]
By Theorem~\ref{thm:checkerboard}, there are at least $n/2$ pairs $0\le i<j<n$ such that $\sum_{(r,s)\in Q(i,i;j-i)}a_{rs}f(r,s)=0$ for every affine function $f$.

\begin{theorem}\label{thm:checkerboard}
Let $n\ge2$ be even and let $A$ be an $n\times n$ sign matrix in which every row and every column has sum zero.
Among the $\binom n2$ principal submatrices of order two, let $k$ be the number of checkerboards and $m$ the number with all four entries equal.
Then $k-m=n/2$.
In particular, at least $n/2$ of the squares $Q(i,i;j-i)$ with $0\le i<j<n$ are checkerboard squares.
\end{theorem}

\begin{proof}
For $0\le i<j<n$, the principal submatrix on indices $i,j$ consists of the four entries of $Q(i,i;j-i)$.
The product $(a_{ii}+a_{jj})(a_{ij}+a_{ji})$ is $-4$ for a checkerboard square and $4$ for a monochromatic square.
In every other case at least one factor is zero.
Since row $i$ and column $i$ both have sum zero, $\sum_{j\ne i}(a_{ij}+a_{ji})=-2a_{ii}$.
Grouping the summands according to the diagonal entry, we obtain
\[
\begin{aligned}
4(m-k)&=\sum_{0\le i<j<n}(a_{ii}+a_{jj})(a_{ij}+a_{ji})\\
&=\sum_{i=0}^{n-1}a_{ii}\sum_{\substack{0\le j<n\\j\ne i}}(a_{ij}+a_{ji})
=-2\sum_{i=0}^{n-1}a_{ii}^2=-2n.
\end{aligned}
\]
Thus $k=m+n/2\ge n/2$.
\end{proof}

The bound $k\ge n/2$ in Theorem~\ref{thm:checkerboard} is best possible for every even $n$.
Let $n=2h$ and let $A$ be the sign matrix with $a_{ij}=1$ if and only if $j-i\equiv r\pmod n$ for some $r\in\{0,\ldots,h-1\}$.
In each row and each column the residues run through $0,\ldots,n-1$ exactly once, so every row and column has sum zero.
All diagonal entries are positive.
For $i<j$, the residues of $j-i$ and $i-j$ are $j-i$ and $n-(j-i)$, so $a_{ij}=a_{ji}=-1$ precisely when $j-i=h$.
Hence the checkerboard squares counted by $k$ are exactly $Q(i,i;h)$ with $0\le i<h$, and $k=h=n/2$.

\begin{corollary}\label{cor:cyclic}
Let $A$ satisfy the hypotheses of Theorem~\ref{thm:checkerboard}, with rows and columns indexed by $C_n=\mathbb Z/n\mathbb Z$.
Among the triples $(i,j,d)\in C_n^3$ with $d\ne0$, let $K$ count those satisfying $a_{ij}=a_{i+d,j+d}=-a_{i+d,j}=-a_{i,j+d}$ and let $M$ count those for which all four entries are equal.
Then $K-M=n^2$ and hence $K\ge n^2$.
\end{corollary}

\begin{proof}
For $t\in C_n$ let $A_t=(a_{i,j+t})_{i,j\in C_n}$.
The column shift preserves the zero row and column sums.
Let $k_t$ and $m_t$ be the counts in Theorem~\ref{thm:checkerboard} for $A_t$, so that $k_t-m_t=n/2$.

The principal submatrix of $A_t$ on two distinct indices $r,s$ corresponds to the two triples $(r,r+t,s-r)$ and $(s,s+t,r-s)$ in $A$.
The two triples are distinct even when $s-r=r-s$, since $r\ne s$.
Interchanging the two rows and the two columns preserves the checkerboard and monochromatic patterns.
Conversely, a triple $(i,j,d)$ with $d\ne0$ determines $t=j-i$ and the ordered pair $(r,s)=(i,i+d)$ uniquely.
Hence $K-M=2\sum_{t\in C_n}(k_t-m_t)=2n\cdot(n/2)=n^2$.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}